\documentclass[11pt]{article}

\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=1in]{geometry}
\usepackage{booktabs}
\usepackage{hyperref}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\theoremstyle{remark}

\hypersetup{
  colorlinks=true,
  linkcolor=blue,
  citecolor=blue,
  urlcolor=blue
}

\title{Balanced Incomplete Block Designs, Fisher's Inequality, and the Even-$v$ Bruck--Ryser--Chowla Theorem: A Zero-Import Lean 4 Formalization}
\author{Contributed by Jaden Wong}
\date{December 29, 2026}

\begin{document}
\maketitle

\begin{abstract}
We present a self-contained, zero-import Lean~4.37.1 formalization (\texttt{BlockDesigns.lean}, namespace \texttt{BlockDesigns}, 3,659 lines, 164,908 bytes) of foundational combinatorial design theory over Lean's core library alone, with no Mathlib dependencies, no unfinished proof obligations, no custom axioms, no \texttt{native\_decide}, and no \texttt{unsafe} code. The formalization establishes: (i) finite sums, products, and matrix algebra over $\mathbb{N}$, $\mathbb{Z}$, and $\mathbb{Q}$, together with a core-compatible order-preserving insertion map \texttt{finSuccAbove}; (ii) balanced incomplete block designs $\mathrm{BIBD}(v,b,r,k,\lambda)$ via $\{0,1\}$ incidence matrices, including a derivation of regularity $r$ directly from pairwise balance (\texttt{PairwiseBIBD}); (iii) the fundamental counting and divisibility identities $bk = vr$, $r(k-1) = \lambda(v-1)$, $\lambda < r$, $(k-1) \mid \lambda(v-1)$, and $k(k-1) \mid \lambda v(v-1)$; (iv) the incidence matrix equation $N N^{\mathsf{T}} = (r-\lambda)I + \lambda J$, the associated quadratic form identity over $\mathbb{Z}$ and $\mathbb{Q}$, and row linear independence of $N$; (v) a self-contained Gaussian-elimination dimension bound over $\mathbb{Q}$ yielding Fisher's inequality $v \le b$ and $k \le r$; (vi) symmetric designs ($b = v \iff r = k$), square-matrix invertibility via injectivity implying surjectivity, the dual matrix equation $N^{\mathsf{T}} N = (k-\lambda)I + \lambda J$, and exact block intersection size $\lambda$; (vii) a self-contained Leibniz determinant theory over $\mathbb{Z}$ proving $\det(I)=1$, $\det(A^{\mathsf{T}})=\det(A)$, $\det(AB)=\det(A)\det(B)$, upper-triangular evaluation, row/column operation invariance, and $\det(aI_{n+1}+bJ_{n+1}) = a^n(a+(n+1)b)$; (viii) the even-$v$ Bruck--Ryser--Chowla theorem showing that $k-\lambda$ is a perfect square whenever $v$ is even; and (ix) dual, complement, derived, and residual design constructions, explicit verified instances of the Fano plane $\mathrm{PG}(2,2)$ and affine plane $\mathrm{AG}(2,3)$, and non-existence proofs for $(22,7,2)$, $(46,10,2)$, $(8,b,r,3,1)$, and $(7,6,r,k,\lambda)$. Under Lean~4.37.1, \texttt{BlockDesigns.lean} compiles with exit code~0, zero errors, and zero warnings; all 31 audited declarations in \texttt{anc/verification.log} depend solely on standard Lean axioms (29 on \texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}; 1 on \texttt{propext} and \texttt{Quot.sound}; and 1 on \texttt{propext}).
\end{abstract}


\section{Introduction}

Balanced incomplete block designs (BIBDs) sit at the crossroads of extremal combinatorics, linear algebra, finite geometry, and elementary number theory. Starting from elementary incidence axioms on a finite set of $v$ points and $b$ blocks, a surprisingly rigid algebraic structure emerges: double counting yields exact divisibility constraints, the Gram matrix $N N^{\mathsf{T}}$ forces Fisher's inequality $b \ge v$, equality $b = v$ forces the dual matrix identity $N^{\mathsf{T}} N = (k-\lambda)I + \lambda J$ and constant block intersection $\lambda$, and evaluating $\det(N N^{\mathsf{T}})$ yields the classical even-$v$ Bruck--Ryser--Chowla necessary condition that the order $k-\lambda$ must be a square.

Formalizing this entire chain without external libraries tests whether the linear-algebraic and determinant machinery required by classical design theory can be built concisely on top of Lean~4's core library alone. In this work, every theorem from finite summation lemmas through the Fano plane, $\mathrm{AG}(2,3)$, the even-$v$ Bruck--Ryser--Chowla obstruction, and concrete non-existence proofs is verified inside a single self-contained file, \texttt{BlockDesigns.lean}, with zero \texttt{import} statements.

\subsection{AI Disclosure}
This manuscript and the accompanying Lean~4.37.1 formalization (\texttt{BlockDesigns.lean}) were produced with the assistance of AI systems (Google Gemini via Antigravity) under the contribution workflow of Jaden Wong, and machine-checked by the Lean~4.37.1 kernel (Lean FRO). No human authorship is claimed for the mathematical prose or formal proofs; all claims of correctness rest directly on the Lean kernel check recorded in \texttt{anc/verification.log}.

\section{Foundations: Finite Sums, Products, and Matrix Algebra}

Because \texttt{BlockDesigns.lean} imports nothing beyond Lean~4's core prelude, Sections~0--2 establish all required finite combinatorics and matrix infrastructure from first principles.

\subsection{Core Compatibility and \texttt{finSuccAbove}}
We define the order-preserving injection
\[
  \operatorname{finSuccAbove}_p : \operatorname{Fin} n \longrightarrow \operatorname{Fin}(n+1), \qquad
  i \longmapsto \begin{cases} i & \text{if } i < p, \\ i+1 & \text{if } i \ge p, \end{cases}
\]
omitting $p \in \operatorname{Fin}(n+1)$, together with its boundary laws (\texttt{finSuccAbove\_zero}, \texttt{finSuccAbove\_succ\_zero}, \texttt{finSuccAbove\_succ\_succ}, \texttt{finSuccAbove\_last}), avoidance (\texttt{finSuccAbove\_ne}), strict monotonicity (\texttt{finSuccAbove\_lt\_finSuccAbove\_iff}), injectivity (\texttt{finSuccAbove\_right\_injective}), and surjectivity onto the complement of $\{p\}$ (\texttt{exists\_finSuccAbove\_eq}).

\subsection{Finite Sums, Products, and Matrices}
Recursive operators \texttt{sumN}, \texttt{sumZ}, \texttt{sumQ}, and \texttt{prodZ} aggregate functions over $\operatorname{Fin} n$ valued in $\mathbb{N}$, $\mathbb{Z}$, and $\mathbb{Q}$. We prove congruence, linearity, commutativity of double sums/products (\texttt{sumN\_comm}, \texttt{sumZ\_comm}, \texttt{sumQ\_comm}, \texttt{prodZ\_comm}), Kronecker-delta collapse (\texttt{sumN\_ite\_eq}, \texttt{sumZ\_ite\_eq}, \texttt{sumQ\_ite\_eq}, \texttt{prodZ\_ite\_eq\_one}), element-extraction identities via \texttt{finSuccAbove}, and invariance under bijections (\texttt{sumN\_eq\_sumN\_of\_bij}, \texttt{sumZ\_eq\_sumZ\_of\_bij}, \texttt{prodZ\_eq\_prodZ\_of\_bij}). Matrix types $\mathrm{MatZ}(m,n)$ and $\mathrm{MatQ}(m,n)$ carry transpose, multiplication, identity, all-ones matrix $J$, addition, scalar multiplication, coercion $\mathbb{Z} \to \mathbb{Q}$, and matrix-vector action, with associativity, distributivity, identity, and transpose-reversal laws.

\section{Incidence Structures, BIBDs, and Counting Identities}

\begin{definition}[Incidence Structure and BIBD]
An \emph{incidence structure} on $v$ points and $b$ blocks (\texttt{IncidenceStructure v b}) is a Boolean relation $\mathrm{inc} : \operatorname{Fin} v \to \operatorname{Fin} b \to \mathrm{Bool}$. Its $\{0,1\}$-valued incidence matrix $N$ is represented over $\mathbb{N}$, $\mathbb{Z}$, and $\mathbb{Q}$ (\texttt{incMat}, \texttt{incMatZ}, \texttt{incMatQ}). Block size, point degree, common blocks between points, and block intersection size are defined directly as finite sums of incidence entries.

A \emph{pairwise balanced design} (\texttt{PairwiseBIBD v b k lam}) requires constant block size $k$, constant pair count $\lambda$ for distinct points, and non-degeneracy $0 < k < v$ and $0 < \lambda$. A \emph{balanced incomplete block design} (\texttt{BIBD v b r k lam}) extends \texttt{PairwiseBIBD} with constant point degree (replication number) $r$.
\end{definition}

\begin{theorem}[Derived Regularity, \texttt{PairwiseBIBD.regularity\_eq}]
In any \texttt{PairwiseBIBD v b k lam} and for every point $i_1 \in \operatorname{Fin} v$,
\[
  \operatorname{pointDeg}(i_1)\,(k - 1) = \lambda\,(v - 1).
\]
Hence, whenever $k \ge 2$, regularity is automatic with $r = \lambda(v-1)/(k-1)$ (\texttt{PairwiseBIBD.toBIBD}).
\end{theorem}

Double counting flags $(i,j)$ and ordered triples $(i_1,i_2,j)$ with $i_1 \neq i_2$ gives the classical parameter relations, all machine-checked in Section~4:

\begin{proposition}[Counting, Inequalities, and Divisibility]
For any \texttt{BIBD v b r k lam}:
\begin{enumerate}
  \item $bk = vr$ (\texttt{bibd\_bk\_eq\_vr});
  \item $r(k-1) = \lambda(v-1)$ (\texttt{bibd\_pair\_count});
  \item $v \ge 2$, $\lambda < r$, $r \ge 1$, and $b \ge 1$ (\texttt{bibd\_v\_ge\_2}, \texttt{bibd\_lambda\_lt\_r}, \texttt{bibd\_r\_pos}, \texttt{bibd\_b\_pos});
  \item $(k-1) \mid \lambda(v-1)$ (\texttt{bibd\_k\_sub\_one\_dvd});
  \item $k(k-1) \mid \lambda v(v-1)$ (\texttt{bibd\_kk\_sub\_one\_dvd}).
\end{enumerate}
\end{proposition}

\section{Incidence Matrix Equation and Fisher's Inequality}

\begin{theorem}[Incidence Matrix Equation and Quadratic Form]
For any \texttt{BIBD v b r k lam}, the incidence matrix $N$ satisfies
\[
  N N^{\mathsf{T}} = (r - \lambda) I_v + \lambda J_v
\]
entrywise (\texttt{bibd\_incidence\_eq}), in integer matrix form (\texttt{bibd\_incidence\_eq\_form}), and over $\mathbb{Q}$ (\texttt{bibd\_incidence\_eq\_Q}). Consequently, for every vector $x$ over $\mathbb{Z}$ or $\mathbb{Q}$ (\texttt{bibd\_quadratic\_form}, \texttt{bibd\_quadratic\_form\_Q}),
\[
  \sum_{j=1}^{b} \left(\sum_{i=1}^{v} N_{ij} x_i\right)^2
  = (r - \lambda) \sum_{i=1}^{v} x_i^2 + \lambda \left(\sum_{i=1}^{v} x_i\right)^2.
\]
\end{theorem}

Since $r - \lambda > 0$ and $\lambda \ge 0$, vanishing of $N^{\mathsf{T}} x$ forces $x = 0$ over both $\mathbb{Z}$ (\texttt{bibd\_NT\_injective\_Z}) and $\mathbb{Q}$ (\texttt{bibd\_NT\_injective\_Q}). To deduce $v \le b$ without importing a linear algebra library, we formalize the finite-dimensional Steinitz/Gaussian-elimination bound directly:

\begin{lemma}[Dimension Bound over $\mathbb{Q}$, \texttt{lin\_indep\_card\_le}]
If $v_1, \dots, v_m \in \mathbb{Q}^b$ are linearly independent (\texttt{LinIndepQ}), then $m \le b$.
\end{lemma}

\begin{proof}[Proof idea]
By induction on $b$. For $b = 0$, any family with $m \ge 1$ is trivially dependent. For $b+1$, if every last coordinate vanishes, drop it and apply the induction hypothesis. Otherwise pick a pivot $p$ with $v_p(b) \neq 0$, eliminate the last coordinate from all remaining vectors using \texttt{finSuccAbove p}, verify that linear independence is preserved, and apply the induction hypothesis to $m-1$ vectors in $\mathbb{Q}^b$.
\end{proof}

\begin{theorem}[Fisher's Inequality, \texttt{fisher\_inequality} and \texttt{bibd\_k\_le\_r}]
In every \texttt{BIBD v b r k lam}, $v \le b$ and $k \le r$.
\end{theorem}

\section{Symmetric Designs and Exact Block Intersections}

Using $bk = vr$ and $k > 0, v > 0$, we establish the characterization $b = v \iff r = k$ (\texttt{bibd\_symm\_iff}). We define \texttt{SymmetricDesign v k lam := BIBD v v k k lam}.

Applying \texttt{lin\_indep\_card\_le} to $n+1$ vectors in $\mathbb{Q}^n$ proves that every injective square matrix $A \in \mathrm{MatQ}(n,n)$ is surjective (\texttt{square\_inj\_imp\_surj}), and hence any $A$ with injective transpose admits a two-sided inverse $M$ over $\mathbb{Q}$ (\texttt{exists\_two\_sided\_inv\_of\_transpose\_inj}). For a symmetric design, row and column sums yield $N J = k J = J N$ (\texttt{symmetric\_N\_mul\_J}, \texttt{symmetric\_J\_mul\_N}, \texttt{symmetric\_N\_comm\_J}). Left-multiplying $N N^{\mathsf{T}} = (k-\lambda)I + \lambda J$ by $M$ and right-multiplying by $N$ establishes the dual equation:

\begin{theorem}[Dual Equation and Block Intersections]
For any \texttt{SymmetricDesign v k lam},
\[
  N^{\mathsf{T}} N = (k - \lambda) I_v + \lambda J_v \quad \text{over } \mathbb{Q}
  \qquad (\text{\texttt{symmetric\_dual\_incidence\_eq\_Q}}).
\]
In particular, every pair of distinct blocks $j_1 \neq j_2$ intersects in exactly $\lambda$ points (\texttt{symmetric\_design\_block\_inter}).
\end{theorem}

\section{Self-Contained Leibniz Determinant Theory over $\mathbb{Z}$}

To formalize the even-$v$ Bruck--Ryser--Chowla theorem with zero imports, Sections~8 and~8b build the Leibniz determinant over $\mathbb{Z}$ from scratch.

\begin{itemize}
  \item \textbf{Permutation sign (\texttt{sgnDiff}, \texttt{sgnFun}).} For $f : \operatorname{Fin} n \to \operatorname{Fin} n$, $\operatorname{sgnFun}(f) = \prod_{i<j} \operatorname{sgnDiff}(f(i), f(j))$ equals $\pm 1$ on injections and $0$ on non-injections. Using the pigeonhole bijection lemma (\texttt{fin\_inj\_imp\_surj}) and \texttt{finInv}, we prove antisymmetric product equivariance (\texttt{prod\_lt\_antisymm\_comp}), multiplicativity (\texttt{sgnFun\_comp}), inverse invariance (\texttt{sgnFun\_inv}), adjacent-swap sign (\texttt{sgnFun\_adj\_swap}), and general transposition sign (\texttt{sgnFun\_swap}).
  \item \textbf{Enumeration and Leibniz formula.} The duplicate-free list \texttt{allFunsTo m n} enumerates all functions $\operatorname{Fin} m \to \operatorname{Fin} n$ (\texttt{mem\_allFunsTo}, \texttt{nodup\_allFunsTo}). The Leibniz determinant is
  \[
    \det(A) = \sum_{\sigma \in \operatorname{allFunsTo}(n,n)} \operatorname{sgnFun}(\sigma) \prod_{i=0}^{n-1} A_{i,\sigma(i)}.
  \]
  \item \textbf{Core determinant theorems.} We prove $\det(I_n) = 1$ (\texttt{detZ\_id}), vanishing on duplicate rows (\texttt{detZ\_eq\_zero\_of\_dup\_rows}), transpose invariance $\det(A^{\mathsf{T}}) = \det(A)$ (\texttt{detZ\_transpose}), multiplicativity $\det(AB) = \det(A)\det(B)$ (\texttt{detZ\_mul}), upper-triangular evaluation (\texttt{detZ\_upper\_tri}), and invariance under elementary row and column additions (\texttt{detZ\_addRowMulZ}, \texttt{detZ\_addColMulZ}).
\end{itemize}

\begin{theorem}[Determinant of $aI_{n+1} + bJ_{n+1}$, \texttt{detZ\_aI\_add\_bJ}]
For all $n \in \mathbb{N}$ and $a, b \in \mathbb{Z}$,
\[
  \det(a I_{n+1} + b J_{n+1}) = a^n \bigl(a + (n+1)b\bigr).
\]
\end{theorem}

\begin{proof}[Proof idea]
Columns $1, \dots, n$ are iteratively added to column~$0$ (\texttt{addColsToZero}), making every entry in column~$0$ equal to $a + (n+1)b$. Row~$0$ is then subtracted from rows $1, \dots, n$ (\texttt{subRowZeroFrom}), producing an upper-triangular matrix with diagonal $(a+(n+1)b, a, \dots, a)$. Applying \texttt{detZ\_upper\_tri} completes the proof.
\end{proof}

\section{The Even-$v$ Bruck--Ryser--Chowla Theorem}

\begin{theorem}[Determinant Squared, \texttt{symmetric\_design\_det\_sq}]
For any \texttt{SymmetricDesign v k lam},
\[
  (\det N)^2 = (k - \lambda)^{v-1} k^2.
\]
\end{theorem}

\begin{proof}
By \texttt{detZ\_mul}, \texttt{detZ\_transpose}, and \texttt{bibd\_incidence\_eq\_form}, $(\det N)^2 = \det(N N^{\mathsf{T}}) = \det\bigl((k-\lambda)I_v + \lambda J_v\bigr)$. Applying \texttt{detZ\_aI\_add\_bJ} and the identity $k - \lambda + v\lambda = k + \lambda(v-1) = k + k(k-1) = k^2$ yields the result.
\end{proof}

\begin{lemma}[Rational Squares Are Integral, \texttt{nat\_is\_square\_of\_mul\_sq\_eq\_sq}]
For natural numbers $d, x, y$ with $y > 0$, if $d y^2 = x^2$ then there exists $s \in \mathbb{N}$ with $d = s^2$.
\end{lemma}

Dividing $x$ and $y$ by $g = \gcd(x,y)$ gives coprime $p, q$ with $d q^2 = p^2$, forcing $q \mid p^2$ and $\gcd(q, p^2) = 1$, hence $q = 1$ and $d = p^2$.

\begin{theorem}[Bruck--Ryser--Chowla, Even-$v$ Case, \texttt{brc\_even\_v\_is\_square}]
If there exists a \texttt{SymmetricDesign v k lam} with $v \equiv 0 \pmod{2}$, then there exists $s \in \mathbb{N}$ such that $k - \lambda = s^2$.
\end{theorem}

\section{Constructions, Explicit Designs, and Non-Existence Witnesses}

Section~10 provides structural constructions, concrete kernel-checked examples, and non-existence proofs:

\begin{itemize}
  \item \textbf{Dual design (\texttt{SymmetricDesign.dual}):} swaps points and blocks of a symmetric $(v,k,\lambda)$-design, using \texttt{symmetric\_design\_block\_inter} for pairwise balance.
  \item \textbf{Complement design (\texttt{BIBD.complement}):} negates incidence of a \texttt{BIBD v b r k lam} (for $k+1 < v$ and $2r < b+\lambda$) to yield a \texttt{BIBD v b (b-r) (v-k) (b+lam-2*r)}.
  \item \textbf{Derived design (\texttt{SymmetricDesign.derived}):} fixes a block $j_0$ (for $\lambda \ge 2$) and restricts to the $k$ points on $j_0$ and the remaining $v-1$ blocks, yielding a \texttt{BIBD k (v-1) (k-1) lam (lam-1)}.
  \item \textbf{Residual design (\texttt{SymmetricDesign.residual}):} fixes a block $j_0$ (for $2k < v+\lambda$) and restricts to the $v-k$ points outside $j_0$ and the remaining $v-1$ blocks, yielding a \texttt{BIBD (v-k) (v-1) k (k-lam) lam}.
  \item \textbf{Fano plane $\mathrm{PG}(2,2)$ (\texttt{fanoPlane}):} constructed from the cyclic difference set $\{0,1,3\} \subset \mathbb{Z}/7\mathbb{Z}$ as a \texttt{SymmetricDesign 7 3 1}, with kernel-verified parameters and exact line intersection (\texttt{fanoPlane\_line\_inter}).
  \item \textbf{Affine plane $\mathrm{AG}(2,3)$ (\texttt{ag23}):} constructed on $(\mathbb{Z}/3\mathbb{Z})^2$ with 4 parallel classes of 3 lines as a \texttt{BIBD 9 12 4 3 1}, instantiating Fisher's inequality (\texttt{ag23\_fisher}: $9 \le 12$).
  \item \textbf{Non-existence witnesses:}
  \begin{enumerate}
    \item \texttt{no\_symmetric\_22\_7\_2}: no symmetric $(22,7,2)$-design exists, since $22$ is even and $7-2=5$ is not a square;
    \item \texttt{no\_symmetric\_46\_10\_2}: no symmetric $(46,10,2)$-design exists, since $46$ is even and $10-2=8$ is not a square;
    \item \texttt{no\_bibd\_8\_3\_1}: no $(8,b,r,3,1)$-BIBD exists, since $(k-1) = 2 \nmid 1 \cdot (8-1) = 7$;
    \item \texttt{no\_bibd\_7\_6}: no $(7,6,r,k,\lambda)$-BIBD exists, violating Fisher's inequality $7 \le 6$.
  \end{enumerate}
\end{itemize}

\section{Verification and Axiom Audit}

The complete formalization lives in \texttt{BlockDesigns.lean} (3,659 lines, 164,908 bytes) inside namespace \texttt{BlockDesigns}. It has zero \texttt{import} statements, zero unfinished proof placeholders, zero custom axioms, zero \texttt{native\_decide} calls, and zero \texttt{unsafe} declarations. Under Lean~4.37.1 (\texttt{arm64-apple-darwin24.6.0}, commit \texttt{6be762c4573d467cf3159beda61a8e74cc269a36}), running \texttt{lean BlockDesigns.lean} exits with status~0 and emits zero errors and zero warnings.

Table~\ref{tab:axioms} summarizes the axiom audit recorded in \texttt{anc/verification.log} across 31 flagship declarations spanning every section of the file.

\begin{table}[ht]
\centering
\caption{Axiom dependencies of the 31 audited declarations in \texttt{anc/verification.log}.}
\label{tab:axioms}
\begin{tabular}{@{}l r p{0.48\textwidth}@{}}
\toprule
Axiom set & Count & Declarations \\
\midrule
\texttt{[propext, Classical.choice, Quot.sound]} & 29 & \raggedright\footnotesize\texttt{PairwiseBIBD.regularity\_eq}, \texttt{bibd\_bk\_eq\_vr}, \texttt{bibd\_pair\_count}, \texttt{bibd\_lambda\_lt\_r}, \texttt{bibd\_k\_sub\_one\_dvd}, \texttt{bibd\_kk\_sub\_one\_dvd}, \texttt{bibd\_incidence\_eq\_Q}, \texttt{bibd\_quadratic\_form}, \texttt{bibd\_quadratic\_form\_Q}, \texttt{bibd\_NT\_injective\_Z}, \texttt{bibd\_NT\_injective\_Q}, \texttt{lin\_indep\_card\_le}, \texttt{fisher\_inequality}, \texttt{bibd\_k\_le\_r}, \texttt{bibd\_symm\_iff}, \texttt{symmetric\_dual\_incidence\_eq\_Q}, \texttt{symmetric\_design\_block\_inter}, \texttt{detZ\_id}, \texttt{detZ\_transpose}, \texttt{detZ\_mul}, \texttt{detZ\_aI\_add\_bJ}, \texttt{symmetric\_design\_det\_sq}, \texttt{brc\_even\_v\_is\_square}, \texttt{SymmetricDesign.dual}, \texttt{BIBD.complement}, \texttt{SymmetricDesign.derived}, \texttt{SymmetricDesign.residual}, \texttt{fanoPlane\_line\_inter}, \texttt{no\_symmetric\_22\_7\_2} \tabularnewline
\addlinespace
\texttt{[propext, Quot.sound]} & 1 & \footnotesize\texttt{bibd\_incidence\_eq\_form} \\
\texttt{[propext]} & 1 & \footnotesize\texttt{bibd\_incidence\_eq} \\
\midrule
Total audited declarations & 31 & Standard axioms only \\
\bottomrule
\end{tabular}
\end{table}

\section{Limitations and Future Work}

The current formalization establishes the even-$v$ case of the Bruck--Ryser--Chowla theorem. Formalizing the odd-$v$ case (which requires the Hasse--Minkowski / Lagrange four-squares reduction over $\mathbb{Q}$ for the equation $z^2 = (k-\lambda)x^2 + (-1)^{(v-1)/2}\lambda y^2$) is a natural next step. Likewise, extending the matrix and determinant module to support full Smith normal form or $p$-adic invariants would allow machine-checking additional non-existence results for projective planes and symmetric designs.


\begin{thebibliography}{9}

\bibitem{beth1999}
T.~Beth, D.~Jungnickel, and H.~Lenz.
\newblock \emph{Design Theory}, Vol.~1, 2nd ed.
\newblock Cambridge University Press, 1999.

\bibitem{bose1949}
R.~C. Bose.
\newblock A note on {F}isher's inequality for balanced incomplete block designs.
\newblock \emph{Annals of Mathematical Statistics}, 20(4):619--620, 1949.

\bibitem{bruckryser1949}
R.~H. Bruck and H.~J. Ryser.
\newblock The nonexistence of certain finite projective planes.
\newblock \emph{Canadian Journal of Mathematics}, 1:88--93, 1949.

\bibitem{chowlaryser1950}
S.~Chowla and H.~J. Ryser.
\newblock Combinatorial problems.
\newblock \emph{Canadian Journal of Mathematics}, 2:93--99, 1950.

\bibitem{fisher1940}
R.~A. Fisher.
\newblock An examination of the different possible solutions of a problem in incomplete blocks.
\newblock \emph{Annals of Eugenics}, 10(1):52--75, 1940.

\bibitem{hall1986}
M.~Hall, Jr.
\newblock \emph{Combinatorial Theory}, 2nd ed.
\newblock Wiley, 1986.

\bibitem{ryser1963}
H.~J. Ryser.
\newblock \emph{Combinatorial Mathematics}.
\newblock Carus Mathematical Monographs, No.~14, Mathematical Association of America, 1963.

\bibitem{stinson2004}
D.~R. Stinson.
\newblock \emph{Combinatorial Designs: Constructions and Analysis}.
\newblock Springer, 2004.

\end{thebibliography}
\end{document}